\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst,needspace}
\usepackage[paper=a4paper,textwidth=15cm,textheight=24.129cm,centering,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all]{hyperref}
\hypersetup{pdfauthor={Ziming Wang},
pdfsubject={Weak L2 eigenvalues, periodization and analytic vectors},
pdftitle={Essential self-adjointness on locally symmetric spaces and eigenvalue multiplicities on pseudo-spheres}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\CC}{C_c^\infty}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Lie}{\mathfrak g}
\newcommand{\pp}{\mathfrak p}
\newcommand{\kk}{\mathfrak k}
\newcommand{\qq}{\mathfrak q}
\newcommand{\hh}{\mathfrak h}
\newcommand{\aaa}{\mathfrak a}
\newcommand{\ttt}{\mathfrak t}
\newcommand{\per}{\mathcal P}

\newcommand{\one}{\mathbf1}

\title{\bfseries Essential self-adjointness on locally symmetric spaces
and eigenvalue multiplicities on pseudo-spheres}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-0.8cm}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
We prove that the Laplace--Beltrami operator of any invariant
pseudo-Riemannian metric on a reductive symmetric space is essentially
self-adjoint on compactly supported smooth functions after passage to
any free, properly discontinuous quotient. This proves the reality
conjecture of Kassel and Kobayashi \cite[Conjecture~11.6]{KK}.
An $L^2$ estimate for periodized translates allows us to construct
analytic vectors by finite propagation on the acting group. The same
estimate gives a lower bound for eigenvalue multiplicities on linear
pseudo-sphere quotients. On every linear or projective anti-de Sitter
three-manifold the multiplicity of $4m(m-1)$ is at least $c_\Gamma m^2$
for all sufficiently large integers $m$.
\end{minipage}
\end{center}
\begingroup
\small
\setlength{\baselineskip}{11pt}
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $X=G/H$ be a reductive symmetric space. We assume that $G$ is a real
reductive Lie group with finitely many connected components and that $H$
is an open subgroup of the fixed point group of an involution of $G$.
Let $\Gamma<G$ be a discrete subgroup acting freely and properly
discontinuously on $X$. A $G$-invariant pseudo-Riemannian metric on $X$
induces a metric and a positive volume density on $M=\Gamma\backslash X$.
We write $\Box_M=\operatorname{div}\nabla$ and use the complex Hilbert space
$L^2(M)$ for this density.

Suppose that $u\in L^2(M)$ is nonzero and satisfies
$\Box_Mu=\lambda u$ in distributions. Must $\lambda$ be real?
Kassel and Kobayashi posed this question in \cite[Conjecture~11.6]{KK}.
The distinction between the minimal and maximal domains is central here.
Write $T_0$ for $\Box_M$ on $\CC(M)$. Formal symmetry gives
$$
 \Dom(T_0^*)=\{u\in L^2(M):\Box_Mu\in L^2(M)
                       \text{ in distributions}\}.
$$
Indeed, the requirement on the right says precisely that
$\varphi\mapsto\langle T_0\varphi,u\rangle$ is bounded in the $L^2$ norm.
Reality of the weak eigenvalues forces both deficiency spaces
$\ker(T_0^*\mp i)$ to vanish. Conversely, essential self-adjointness
identifies $T_0^*$ with the self-adjoint closure, giving reality.
This also explains the distinction from the existence of a self-adjoint
extension in \cite[Question~1.1(c)]{KK}. Complex conjugation exchanges
the two deficiency spaces, so their dimensions agree even before one
proves that they vanish.

Kassel and Kobayashi \cite[Theorem~1.8]{KK} proved essential
self-adjointness in their Main Setting~1.5. In particular, the discrete
group is contained in a reductive subgroup $L$ acting properly on $X$,
and the complexification of $X$ is spherical for $L_{\C}$.
Their group manifold result \cite[Theorem~1.12(2)]{KK} treats discrete
groups contained in $G'\times K'$, with $K'$ maximal compact in $G'$.
In the compact standard setting of Type~I, Mehdi and Olbrich
\cite[Theorem~7.3]{MO} treat a larger algebra of invariant differential
operators. For the Laplacian, we remove the requirement of a standard
quotient. In general the action of $G$ on $X$ does not descend to $M$.
Our proof estimates how much the $L^2$ norm can increase when we
translate on $X$ and then sum over $\Gamma$.

\subsection{Main results}
\begin{theorem}\label{th:main}
For every $X,\Gamma$ and metric as above, the operator
$\Box_M$ on $\CC(M)$ is essentially self-adjoint in $L^2(M)$.
In particular, if $u\in L^2(M)$ is nonzero and $\Box_M u=\lambda u$
in distributions, then $\lambda\in\R$.
\end{theorem}

The hypotheses allow nonstandard quotients and infinitely generated
groups. Neither compactness nor finite volume is assumed. The spectral
assertion concerns eigenvalues in the weak sense, without an assertion
of isolation or finite multiplicity.

Let a connected Lie group $G$ with reductive Lie algebra act smoothly
on a manifold $Y$ preserving a smooth positive density. Let $\Gamma<G$ be discrete, acting freely and properly
discontinuously on $Y$. For
$f\in\CC(Y)$ write $\pi(g)f(y)=f(g^{-1}y)$. A real
$\Ad(G)$-invariant symmetric tensor $c\in\operatorname{Sym}^2\Lie$
defines a central element $C=\sum c_{ij}X_iX_j$ in the enveloping
algebra, in any basis with $c=\sum c_{ij}X_i\otimes X_j$.
The operator $d\pi(C)$ therefore descends to $\Gamma\backslash Y$.

\begin{theorem}\label{th:central}
Each such descended operator is essentially self-adjoint on
$\CC(\Gamma\backslash Y)$. The self-adjoint closures associated to
any finite collection of these tensors commute strongly.
\end{theorem}

The two parts of the paper use the same periodization estimate. Write
$$
             \per f(\Gamma y)=\sum_{\gamma\in\Gamma}f(\gamma^{-1}y).
$$
For a compact set $D\subset Y$ and any left invariant Riemannian
distance on $G$ we prove
\begin{equation}\label{eq:intro}
      \|\per\one_{gD}\|_{L^2(\Gamma\backslash Y)}\le C_{D,\Gamma} e^{b_0 d(e,g)} .
\end{equation}
The square is a sum of intersection volumes. By comparing two Cartan
decompositions we move one of the two sets into a fixed compact
neighborhood before applying properness. A pointwise orbit bound is
unnecessary. The distinction is relevant even in dimension three,
where Kannaka \cite{Ka1} exhibited properly discontinuous
groups with arbitrarily fast growth of a pointwise count.

On the group we represent heat averages by a Gaussian integral of
waves. A partition in wave time depending on the order of differentiation
allows us to use finite propagation together with \eqref{eq:intro}.
This produces a dense space of analytic vectors for the minimal
closure. All commutations of differential expressions in this construction
are performed on compactly supported smooth functions.

Our second application of \eqref{eq:intro} concerns quotients of quadrics.
For integers $p,q\ge1$ let
$$
 X_{p,q}=\{(x,y)\in\R^{p+1}\times\R^q:|x|^2-|y|^2=1\}
$$
with metric induced by the displayed quadratic form. Write $M$ for a
quotient by a discrete $\Gamma<O(p+1,q)$ acting freely and properly
discontinuously, and let $m_M(\lambda)$ be the dimension of the weak
$L^2$ eigenspace of $\Box_M$ at $\lambda$.

\begin{theorem}\label{th:mult}
There are $c_\Gamma>0$ and $N_\Gamma$ such that, for every integer
$N\ge N_\Gamma$, with $N$ even if $-I\in\Gamma$,
$$
              m_M\left(-(N+p-1)(N-q)\right)\ge c_\Gamma N^{p+q-1}.
$$
In particular there are infinitely many distinct eigenvalues.
\end{theorem}

Reversing the metric changes the sign of every eigenvalue.
For $p=1,q=2$ use the opposite metric of curvature $-1$ and set $N=2m$.
We obtain $m_M(4m(m-1))\gg_\Gamma m^2$ on both the linear and the
projective anti-de Sitter model. For the projective model take the
full inverse image of the acting group in the orthogonal group.
This is a finite covering of groups with kernel $\{I,-I\}$, and
the lifted action on the linear model is free and proper. In fact, each
stabilizer must lie in the kernel and $-I$ has no fixed point. Properness
follows by projecting compact sets and using finiteness of the kernel. We make
no assertion about this eigenvalue sequence on the universal cover.
All isometries of the connected quadric are restrictions of linear
isometries. Indeed, at a chosen point extend the prescribed differential
from the tangent space by sending the normal vector given by the point
to the corresponding normal at its image. The orthogonal map so obtained
has the same isometric first jet, which determines the isometry by
the exponential map and connectedness. In the projective model one
first chooses lifts of the point and its image and applies the same
argument to the induced projective isometry.

Kassel and Kobayashi \cite{KKP} constructed eigenfunctions by generalized
Poincar\'e series for sharp groups. See also Kobayashi \cite{Ko} for the
three-dimensional existence problem. Kannaka \cite{Ka1} asked whether
an eigenvalue must still exist for non-sharp groups and produced examples
with infinitely many eigenvalues. His multiplicity theorem
\cite[Theorem~3.1]{Ka2} uses a uniform exponential orbit count.
Here \eqref{eq:intro} controls the absolute sum in $L^2$, and a local
Gram estimate separates a family of eigenfunctions with the same eigenvalue.

In some standard cases infinite multiplicity is already known.
For compact quotients of anti-de Sitter space of dimension $2n+1$
by torsion-free uniform lattices in $U(1,n)$, Mehdi and Olbrich
\cite[Theorem~8.1(c)]{MO} obtain infinite multiplicity at $\ell^2-n^2$
for each integer $\ell\ge1$, in curvature $-1$.
For $n=1$ and $\ell=2m-1$ this includes the sequence $4m(m-1)$.
See also the result recorded in \cite[Fact~6.7]{KaKo} for standard
quotients and parameters away from the walls. Theorem~\ref{th:mult}
gives a lower bound without a standardness or sharpness assumption.
For a compact linear quotient, Corollary~\ref{cor:uniform} uses one
neighborhood of the inclusion for all sufficiently large $N$.

\subsection{Organization}
Section~\ref{sec:geom} proves the integrated count.
Section~\ref{sec:analytic} proves Theorem~\ref{th:central}, and
Section~\ref{sec:symmetric} identifies the tensor giving
Theorem~\ref{th:main}. Sections~\ref{sec:seed} and \ref{sec:gram} use
the same count to prove Theorem~\ref{th:mult} directly by periodization.
Section~\ref{sec:stable} treats deformations.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Inner products are linear in the first variable. The quotient
density makes the covering map locally measure preserving.
\item Unless a domain is specified, $\|\cdot\|_2$ refers to the space on
which the function is defined. We write $A\lesssim B$ if $A\le CB$
and $A\sim B$ if both comparisons hold. Constants may depend on the
fixed geometric data. Uniformity in a family is stated explicitly.
\item For a closed operator $A$, $\Dom(A)$ denotes its domain. Strong
commutation of self-adjoint operators means commutation of their
spectral projections.
\end{itemize}

\section{An integrated orbit bound}\label{sec:geom}
\subsection{A translation comparison}
Write $\rho(g)=d(e,g)$ for a left invariant Riemannian distance on
$G$, and $B_R=\{g:\rho(g)\le R\}$. Any two such distances are
comparable by comparing lengths. In particular we may choose convenient
inner products. The balls are compact by completeness, and
$\rho(gh)\le\rho(g)+\rho(h)$. We first compare a conjugate of $\gamma$
with $\gamma$ itself. The essential point is that the factor on the
right of $\gamma$ will stay in a fixed compact set as $g$ varies.

\begin{lemma}\label{lem:shift}
If $G$ is connected with reductive Lie algebra, there is $b\ge1$ such
that for all $g,\gamma\in G$ there are $a,c\in G$ with
$$
             a g^{-1}\gamma g=\gamma c,\quad
             \rho(a)\le b(1+\rho(g)),\quad \rho(c)\le b .
$$
\end{lemma}

\begin{proof}
We first give the argument for a connected semisimple group with
finite center. Fix a Cartan decomposition with maximal compact subgroup
$K$ and closed positive chamber $\overline{\aaa^+}$. Write
$$
 \gamma=k_1\exp(A)k_2,\quad
 g^{-1}\gamma g=l_1\exp(B)l_2,\quad A,B\in\overline{\aaa^+}.
$$
The Cartan projection satisfies $\|A-B\|\lesssim \rho(g)$.
Indeed on the Riemannian symmetric space the logarithm at the origin
is distance nonincreasing by nonpositive curvature. Taking a tangent
vector to its chamber representative is also distance nonincreasing.
For the latter assertion the distance between two isotropy orbits is
the distance between their representatives in the same closed chamber.
For regular vectors, maximizing the scalar product over one orbit
makes the two vectors commute by differentiation. After simultaneous
conjugation into a maximal abelian subspace, the maximum over the Weyl
group is attained in a common chamber. Continuity gives the assertion
on the walls. These are the usual Cartan decomposition properties
\cite{Hel}. This proves the bound for right multiplication since the
distance between $sK$ and $sgK$ is bounded by a constant times
$\rho(g)$. Inversion acts by a fixed linear isometry on Cartan
projections, so the same bound holds for left multiplication.
Now take
$$
                a=k_1\exp(A-B)l_1^{-1},\quad c=k_2^{-1}l_2 .
$$
Compactness of $K$ gives the result. A central vector group factor
is unchanged by conjugation.

For completeness we give the details for arbitrary connected covers.
The simply connected group of a reductive Lie algebra is a product of
a vector group and a simply connected semisimple group. Lift $g$ along
a shortest path from the identity and choose any lift of $\gamma$.
Proving the assertion for these lifts suffices, by the covering map.
Only the semisimple factor $S$ requires attention.

Use the Cartan inner product on $\mathfrak s=\kk\oplus\pp$. Here
$\mathfrak s$ denotes the Lie algebra of $S$. Write $K$ for the inverse
image of the maximal compact subgroup of the adjoint group. Its
adjoint action is compact and isometric, although $K$ itself may be
noncompact. The polar decomposition $s=k(s)\exp P(s)$, $P(s)\in\pp$,
follows by lifting the polar decomposition of the adjoint group.
In particular $K$ is connected, since the polar decomposition identifies
$S$ with $K\times\pp$. The chamber bound just proved continues to hold
after projection to the adjoint group. We also have
\begin{equation}\label{eq:polar}
              d_K(k(s),k(sg))\le 2\rho(g)
\end{equation}
in the induced bi-invariant metric on $K$. To check this, along a
smooth path $s=k\exp P$ write
$\xi=s^{-1}s'$, $\kappa=k^{-1}k'$ and $L=\ad P$. Logarithmic
differentiation gives
$$
 \xi=e^{-L}\kappa+\frac{1-e^{-L}}{L}P',\quad
 \kappa=\xi_{\kk}+\tanh(L/2)\xi_{\pp}.
$$
To verify the second equality, use $L\kk\subset\pp$ and
$L\pp\subset\kk$ to separate the two components of the first one.
$$
 \xi_{\kk}=\cosh(L)\kappa+\frac{1-\cosh(L)}{L}P',
 \quad
 \xi_{\pp}=-\sinh(L)\kappa+\frac{\sinh(L)}{L}P'.
$$
Multiplying the second identity by $\tanh(L/2)$ and adding the first
cancels $P'$ and leaves $\kappa$. The quotients at zero are defined
by continuity. Since $L$ is self-adjoint for the
Cartan inner product, $\|\kappa\|\le2\|\xi\|$. Integration proves
\eqref{eq:polar}. Also $k(s^{-1})=k(s)^{-1}$, so we may multiply on
the left as well.

Write the two lifts in $S$ as
$k u\exp(A)u^{-1}$ and $l v\exp(B)v^{-1}$. Here $k,l$ are the polar
factors and $u,v\in K$ can be chosen in a fixed compact set by lifting
chamber rotations from the compact adjoint image using finitely many
local sections. By \eqref{eq:polar}, $d_K(k,l)\le4\rho(g)$.
Choose
$$
            a=k u\exp(A-B)v^{-1}l^{-1},\quad c=u v^{-1}.
$$
Conjugation by $l$ preserves the distance from the identity, so the
required bound follows by factoring $kl^{-1}$ on the left.
We may take both comparison elements to be trivial on the central
vector factor. Projection to $G$ proves the lemma.
\end{proof}

\subsection{Periodization on a quotient}
Let $Y$ and $\Gamma$ be as in Theorem~\ref{th:central}. Write $|D|$
for the measure of a Borel set in $Y$. For compact $D$ let
$n_D=\per\one_D$. Properness implies that this is bounded for each
fixed $D$. More precisely, any point belongs to at most
$$
              m_D=\#\{\gamma\in\Gamma:\gamma D\cap D\ne\varnothing\}
$$
translates of $D$, by comparing with any one such translate.

\begin{proposition}\label{prop:mean}
For each compact $D\subset Y$ there is a constant $C_{D,\Gamma}$ and
there is $b_0$ depending only on the group and the chosen metric such that
$$
                  \|n_{B_R D}\|_{L^2(\Gamma\backslash Y)}
                       \le C_{D,\Gamma} e^{b_0R}\quad(R\ge1).
$$
\end{proposition}
\begin{proof}
The ball $B_R$ is covered by $O(e^{b_1 R})$ left translates of $B_1$.
Indeed $B_2$ has a finite such cover, and $B_j=B_1^j$ for positive
integers $j$ by subdivision of a minimizing geodesic. Induct on $j$.
It follows that $|B_R D|\lesssim_D e^{b_1R}$. The same covering gives
an exponential bound on Haar volume.

For any $g$ with $\rho(g)\le R$, unfolding the square gives
$$
  \|n_{gD}\|_2^2
     =\sum_{\gamma\in\Gamma}|gD\cap\gamma gD|
     =\sum_{\gamma\in\Gamma}|D\cap g^{-1}\gamma gD| .
$$
All terms are nonnegative. For each $\gamma$, translation by $a$ in
Lemma~\ref{lem:shift} sends the last intersection into
$B_{b(1+R)}D\cap\gamma D'$, where $D'=B_b D$ is fixed. Hence
$$
          \|n_{gD}\|_2^2\le m_{D'}\,|B_{b(1+R)}D|.
$$
To pass to the entire ball, cover $B_R$ by $m\lesssim e^{b_1R}$
left translates $g_iB_1$, discarding those disjoint from $B_R$.
Then $\rho(g_i)\le R+1$. Apply the preceding estimate with
$D_1=B_1D$ in place of $D$ to obtain
$$
 \|n_{B_R D}\|_2
 \le\sum_{i=1}^m\|n_{g_iD_1}\|_2
 \lesssim_{D,\Gamma} e^{(b_1+bb_1/2)R}.
$$
In particular, the only dependence on $\Gamma$ is through the
overlap number of the fixed compact set $B_bD_1$.
\end{proof}

For $f\in\CC(Y)$ and $\kappa\in\CC(G)$ define
$$
      J_f\kappa=\per\left(\int_G\kappa(g)\pi(g)f\,dg\right).
$$
The integral before periodization is smooth and supported in the compact
set $(\supp\kappa)(\supp f)$. Its periodization belongs to
$\CC(\Gamma\backslash Y)$. On bounded sets of
$g$ the periodizations are locally finite with a common compact support
on the quotient. By Proposition~\ref{prop:mean},
\begin{equation}\label{eq:weighted}
       \|J_f\kappa\|_2\le C_f\int_G e^{b_0\rho(g)}|\kappa(g)|\,dg .
\end{equation}
Constants here may depend on $\Gamma$. We will also use
\begin{equation}\label{eq:ball}
       \|J_f\kappa\|_2\le C_f e^{b_2 R}\|\kappa\|_{L^2(G)}
                   \quad\text{if }\supp\kappa\subset B_R,\ R\ge1,
\end{equation}
by the Haar volume bound. No action of $G$ on the quotient is required.

\section{Analytic vectors in the minimal domain}\label{sec:analytic}
\subsection{Commuting differential expressions on the group}
Fix a left invariant Riemannian metric on $G$ with orthonormal
left invariant frame $X_1,\ldots,X_n$. Reductivity implies
unimodularity, so $E=-\sum_i X_i^2$ is the nonnegative Riemannian
Laplacian. We use its self-adjoint realization on the complete group.
For $C$ as in Section~1 write $T$ for the descended differential
operator with test domain $\CC(\Gamma\backslash Y)$. This operator
is symmetric. Indeed the infinitesimal action on $Y$ is formally
skew-adjoint by invariance of the density, and formal symmetry of the
quadratic expression can be checked in local lifts.

For a fixed $f\in\CC(Y)$ one has
\begin{equation}\label{eq:int}
                    T J_f\kappa=J_f(C\kappa),\quad \kappa\in\CC(G).
\end{equation}
In this formula $C$ acts by left invariant derivatives on $G$.
Before periodization, $d\pi(C)$ commutes with $\pi(g)$ by $\Ad$-invariance.
The derivative of $\pi(g\exp(tX_i))f$ at zero is $\pi(g)d\pi(X_i)f$.
Integrating by parts twice in $g$ gives \eqref{eq:int} since the
coefficients are symmetric and Haar measure is right invariant.
Finally the action of $d\pi(C)$ commutes with the locally finite sum.

\begin{lemma}\label{lem:ell}
For each finite collection $C_1,\ldots,C_b$ of such operators there is
$A\ge1$ such that for any word of length $j$ and any $h\in\CC(G)$,
$$
   \|C_{i_1}\cdots C_{i_j}h\|_{L^2(G)}
            \le A^j\|(1+E)^j h\|_{L^2(G)}.
$$
\end{lemma}
\begin{proof}
The integrated Bochner identity gives
$\|\nabla^2 h\|_2^2\le\|E h\|_2^2+c\|\nabla h\|_2^2$, since the Ricci
tensor is bounded below by left invariance. The connection coefficients
of the frame are constant, and $\|\nabla h\|_2^2=\langle Eh,h\rangle$.
Thus all the second order expressions are controlled by $A\|(1+E)h\|_2$.
On the test domain each $C_i$ commutes with $E$ by centrality. Moving
$1+E$ through the remaining word and iterating proves the estimate.
\end{proof}

\subsection{Gaussian averages of compactly supported waves}
Fix $\varphi\in\CC(G)$ supported in $B_{R_0}$, $R_0\ge1$, and set
$$
            W(s)=\cos(s\sqrt E)\varphi,\quad
            g_t(s)=(4\pi t)^{-1/2}e^{-s^2/(4t)},\quad t>0 .
$$
The complete Riemannian wave equation gives a smooth solution with
support in $B_{R_0+|s|}$ and $\|W(s)\|_2\le\|\varphi\|_2$.
We use finite propagation only for this auxiliary elliptic operator
on $G$ \cite[Section~1]{CGT}. It follows from \eqref{eq:ball} that
\begin{equation}\label{eq:vector}
       v_t=\int_{\R}g_t(s)J_f W(s)\,ds
                         \quad\text{exists in }L^2(\Gamma\backslash Y).
\end{equation}
This is a Bochner integral. On bounded $s$-intervals the vectors
$W(s)$ have a common compact support, so \eqref{eq:ball} gives continuity
of $s\mapsto J_f W(s)$ in $L^2$. For $0<t\le1$, substitute $s=\sqrt t\,u$.
The resulting integrand is bounded in norm by
$C_{f,\varphi}\exp(-u^2/4+b_2|u|)$. Dominated convergence gives
$v_t\to J_f\varphi$ as $t\downarrow0$.

\begin{proposition}\label{prop:analytic}
For any finite family as in Lemma~\ref{lem:ell}, $v_t$ is in the
domain of every word in the closures of the corresponding $T_i$.
There are constants $A_0,A_1$ depending on the fixed data, including $t$,
such that
\begin{equation}\label{eq:fact}
          \|\overline T_{i_1}\cdots\overline T_{i_j}v_t\|_2
                         \le A_0 A_1^j j! .
\end{equation}
The value is unchanged by permuting the word.
\end{proposition}
\begin{proof}
Fix $j\ge1$. To control the derivatives of the wave time cutoff we
choose a partition depending on $j$. Let $h=2j$, choose a nonnegative
$\eta\in\CC((-1,1))$ of integral one, and define
$$
  \eta_h(s)=\sqrt h\,\eta(\sqrt h\,s),\quad
  \chi_n=\one_{[n,n+1)}*\eta_h^{*h}\quad(n\in\Z).
$$
The superscript denotes $h$ convolutions of the same factor.
Then $\sum_n\chi_n=1$, the support of $\chi_n$ lies in
$[n-\sqrt h,n+1+\sqrt h]$, and
$$
              \|\chi_n^{(l)}\|_\infty\le(C\sqrt h)^l,\quad 0\le l\le h .
$$
For this bound place the derivatives on distinct convolution factors.
Also
$$
             |g_t^{(l)}(s)|\le C_t(C_t\sqrt h)^l e^{-s^2/(8t)}
                                      \quad(0\le l\le h).
$$
For $l>0$ use Cauchy's inequality on the complex circle of radius
$\sqrt l$ about $s$. On that circle
$\operatorname{Re}((s+z)^2)\ge s^2/2-2l$, and
$l!\,l^{-l/2}\le l^{l/2}$.

Write $\varphi_n=\int_{\R}g_t(s)\chi_n(s)W(s)\,ds$. This belongs to
$\CC(G)$ with support in $B_{R_0+|n|+1+\sqrt h}$. For a word $C_I$
of length $l\le j$, the wave equation and integration by parts give
\begin{align*}
 \|C_I\varphi_n\|_2
 &\le A^l\|(1+E)^l\varphi_n\|_2\\
 &\le A^l\|\varphi\|_2
       \int_{\R}|(1-\partial_s^2)^l(g_t\chi_n)(s)|\,ds\\
 &\le C_t\|\varphi\|_2 (C_t' j)^l
           \int_{n-\sqrt h}^{n+1+\sqrt h}e^{-s^2/(8t)}\,ds .
\end{align*}
The last step is Leibniz's rule and the two derivative estimates.
With $T_I$ denoting the corresponding word on the test domain,
\eqref{eq:int} and \eqref{eq:ball} imply
\begin{equation}\label{eq:sum}
 \sum_n\|T_I J_f\varphi_n\|_2
 \le C_{t,f,\varphi}(C_t' j)^l(2\sqrt h+3)e^{c\sqrt h}
               \int_{\R} e^{-s^2/(8t)+b_2|s|}\,ds .
\end{equation}
Indeed $|n|\le |s|+1+\sqrt h$ on the interval being integrated,
and at most $2\sqrt h+3$ of these intervals contain $s$.
The Gaussian integral is finite. For $l=j$ use $j^j\le e^j j!$
and $(2\sqrt h+3)e^{c\sqrt h}\le C^j$, since $h=2j$.
This gives the required factorial bound with constants independent
of the word.

It remains to check that the sums just estimated compute the
operators on their minimal domains. For fixed $j$ let
$u_m=\sum_{|n|\le m}J_f\varphi_n$. On the support of each $\chi_n$
the waves are supported in a common ball, so \eqref{eq:ball} permits
$J_f$ to pass through the integral defining $\varphi_n$. Consequently
$$
 u_m=\int_{\R}g_t(s)\left(\sum_{|n|\le m}\chi_n(s)\right)J_fW(s)\,ds
 \longrightarrow v_t
 \quad\text{in }L^2(\Gamma\backslash Y).
$$
Here the parenthesized sum lies in $[0,1]$ and tends to one, and the
norm of the integrand in \eqref{eq:vector} is integrable.

Fix $I=(i_1,\ldots,i_j)$. For $1\le r\le j$, let $w_r$ be the limit of
$T_{i_r}\cdots T_{i_j}u_m$, which exists by \eqref{eq:sum}, and set
$w_{j+1}=v_t$. Each $u_m$ belongs to the common test domain, which is
preserved by the differential expressions. Closedness of
$\overline T_{i_r}$ gives
$$
 w_{r+1}\in\Dom(\overline T_{i_r}),\quad
 \overline T_{i_r}w_{r+1}=w_r,\quad r=j,j-1,\ldots,1 .
$$
This proves \eqref{eq:fact} without assuming closedness of a product.
For all permutations the same $u_m$ may be used. Commutation on test
functions makes the limiting values equal. The partition depends on $j$,
but the vector $v_t$ and its images under the closed operators are fixed.
\end{proof}

\subsection{Self-adjointness and strong commutation}
The span of the vectors in \eqref{eq:vector}, with $t,f,\varphi$
variable, is dense. First let $t\downarrow0$. Then let $\varphi$ range
over a smooth approximate identity supported near the group identity.
The functions $\int\varphi(g)\pi(g)f\,dg$ tend to $f$ with support in
a common compact set, so $J_f\varphi\to\per f$ in $L^2$ by properness.
Every member of $\CC(\Gamma\backslash Y)$ is $\per f$ for some
$f\in\CC(Y)$, by a finite partition of unity over evenly covered
neighborhoods of its support. Proposition~\ref{prop:analytic} and
Nelson's analytic vector theorem \cite{Nel} applied to each closed
symmetric $\overline T_i$ show that it is self-adjoint.

Let $A,B$ be two of these self-adjoint closures. For $u,v$ in the dense
span consider the functions
$$
 F(t,s)=\langle e^{itA}u,e^{-isB}v\rangle,\quad
 G(t,s)=\langle e^{isB}u,e^{-itA}v\rangle .
$$
Each is real analytic on $\R^2$. For instance, at $(t_0,s_0)$ one obtains
the two vector series for $F$ by multiplying the series at zero by the
fixed unitaries $e^{it_0A}$ and $e^{-is_0B}$, respectively. Their inner
product is an absolutely convergent double series near $(t_0,s_0)$.
By Proposition~\ref{prop:analytic} and symmetry,
$$
 \partial_t^r\partial_s^l(F-G)(0,0)
 =i^{r+l}\langle (B^l A^r-A^r B^l)u,v\rangle=0
 \quad (r,l\ge0).
$$
Thus $F=G$ everywhere by the real analytic identity theorem. Density
yields $e^{isB}e^{itA}=e^{itA}e^{isB}$ for all $s,t$, which is equivalent
to strong commutation. This completes the proof of Theorem~\ref{th:central}.

\section{Invariant metrics on symmetric spaces}\label{sec:symmetric}
\subsection{The quadratic tensor}
We explain why arbitrary invariant metrics are included. Let
$\Lie=\hh\oplus\qq$ be the symmetric decomposition and let $b$ be the
given nondegenerate symmetric form on $\qq$. It is $\hh$-invariant.
The subalgebra $\ttt=\hh'\oplus\qq$, with $\hh'=[\qq,\qq]$, is an
ideal of $\Lie$ by the bracket relations and Jacobi. It is reductive.

Define a form $B$ on $\ttt$ by
$$
 B|_{\qq}=b,\quad B(\hh',\qq)=0,\quad
 B([x,y],A)=b([A,x],y)\quad(x,y\in\qq,\ A\in\hh').
$$
For well-definedness let
$R(x,y,z,w)=b([[x,y],z],w)$. It is skew in each pair and satisfies
the first Bianchi identity by Jacobi. These give the pair symmetry
$R(x,y,z,w)=R(z,w,x,y)$. Indeed, writing $D(x,y,z,w)=R(x,y,z,w)-R(z,w,x,y)$, Bianchi in
both terms and skew-symmetry give
$D(x,y,z,w)=R(y,z,w,x)-R(w,x,y,z)=D(y,z,w,x)$.
Applying two cyclic shifts also gives $-D(x,y,z,w)$, so $D=0$.
In particular, if $\sum_i[x_i,y_i]=0$, then
$$
 \sum_i b([[z,w],x_i],y_i)=\sum_i b([[x_i,y_i],z],w)=0.
$$
Since such brackets span $\hh'$, this proves that the prescription
is independent of the presentation of its first argument. Pair symmetry
also gives symmetry of $B$. Invariance under $\hh$ follows
from Jacobi and invariance of $b$. Invariance under $\qq$ follows
from the mixed formula and the bracket relations.
Since $b$ is nondegenerate and $B(\hh',\qq)=0$, the radical of $B$
is contained in $\hh'$. If $A\in\hh'$ belongs to the radical, then $[A,\qq]=0$ and hence
$[A,\ttt]=0$. But $A\in[\ttt,\ttt]$, whose intersection with the
center of the reductive algebra $\ttt$ is zero. Thus $B$ is nondegenerate.

Its inverse defines an invariant tensor in $\operatorname{Sym}^2\ttt$,
which we view in $\operatorname{Sym}^2\Lie$. It is invariant under
the connected group since a reductive Lie algebra splits as the sum
of the ideal $\ttt$ and a commuting ideal. The corresponding
$d\pi(C)$ has principal symbol at the base point given by $b^{-1}$,
as directions in $\hh'$ vanish there. This agrees with the principal
symbol of the Laplace--Beltrami operator, using the same differential
operator convention for both. By invariance the symbols agree on
the whole connected component. The difference is real, formally
symmetric, of order at most one and kills constants. Its first order
part must vanish by formal symmetry and its zeroth order part vanishes
as well.

\subsection{Passage to the quotient}
If $G$ is connected, Theorem~\ref{th:central} applies. In general
$\Gamma_0=\Gamma\cap G^\circ$ has finite index. Each component of $X$
is a $G^\circ$-orbit and carries the conjugate symmetric decomposition
at its own base point. Apply the connected case on each component of
$\Gamma_0\backslash X$. An $L^2$ distributional eigenfunction for a
nonreal eigenvalue on $M$ pulls back to such a function on this finite
cover. Indeed its squared norm is multiplied by $[\Gamma:\Gamma_0]$
and the eigenvalue equation pulls back in the local charts of the
covering. On each component the pullback belongs to the domain of the
adjoint of the test operator. By the connected case this adjoint is
self-adjoint, so the pullback vanishes. In particular both deficiency spaces of
$\Box_M|_{\CC(M)}$ are zero, since vectors in them are precisely
the weak $L^2$ solutions at $i$ and $-i$. This proves essential
self-adjointness. Any weak $L^2$ eigenfunction belongs to the domain
of the adjoint, which now equals the self-adjoint closure. This
proves Theorem~\ref{th:main}.

\section{Eigenfunctions on pseudo-sphere quotients}\label{sec:seed}
\subsection{A family of elementary solutions}
We now prove Theorem~\ref{th:mult}. Let $d=p+q$, $k=d-1$ and
$Q(x,y)=|x|^2-|y|^2$. Denote its polar form by $\langle\, ,\,\rangle_Q$.
Write $x=(x_1,x_2,x')$. On $X=X_{p,q}$ consider
$$
                  \psi_N(x,y)=\frac{(x_1+i x_2)^N}{|x|^{2N+p-1}} .
$$
On the positive cone the same expression is homogeneous of degree
$s=-N-p+1$ and is annihilated by $\Delta_x-\Delta_y$. Indeed, it is independent of $y$. For the homogeneous harmonic polynomial
$H_N(x)=(x_1+i x_2)^N$, Euler's identity gives
$$
 \Delta_x(|x|^\alpha H_N)
 =\alpha(\alpha+2N+p-1)|x|^{\alpha-2}H_N .
$$
The coefficient vanishes for $\alpha=-2N-p+1$, also when $p=1$. In the radial coordinate $r=\sqrt{Q}$ the
ambient metric is $dr^2+r^2 g_X$, so
$$
       \Box_X\psi_N=-s(s+d-1)\psi_N=-(N+p-1)(N-q)\psi_N .
$$
This is an extremal vector of the type used in \cite{KKP,Ka2}.
Its modulus is
\begin{equation}\label{eq:mod}
   |\psi_N|=(1+|y|^2)^{-(N+p-1)/2}
          \left(1-\frac{|x'|^2}{1+|y|^2}\right)^{N/2}.
\end{equation}
It attains one precisely on $C_0=X\cap P_0$, where $P_0$ is the
oriented positive plane spanned by the first two coordinate vectors.

For an oriented positive plane $P$ in a sufficiently small open set
of the orbit of $P_0$, choose a smooth local section
$g_P\in SO_0(p+1,q)$ with $g_PP_0=P$. Use a relatively compact
parameter set inside this open set. Write
$$
        C_P=X\cap P,\quad \psi_{N,P}(z)=\psi_N(g_P^{-1}z).
$$
We fix the full frame, including its complementary vectors. The
maximizing circle depends only on $P$, while the modulus away from
this circle may depend on the complementary frame.

\subsection{Convergence of the series}
Write $\rho_X(x,y)=\operatorname{arsinh}|y|$ and
$D_j=\{z:\rho_X(z)\le j\}$. Each point of $D_j$ can be obtained from
the first coordinate vector by compact rotations and one hyperbolic
rotation with parameter of absolute value at most $j$. The parameter
may have either sign, which also covers $q=1$. Proposition~\ref{prop:mean} gives
\begin{equation}\label{eq:count}
       \|n_{D_j}\|_{L^2(M)}\le C_\Gamma e^{b_3 j}\quad(j\ge1).
\end{equation}
Indeed $D_j\subset B_{c(j+1)}o$ for a fixed base point $o$.
To pass from the identity component to the full group, set
$\Gamma_0=\Gamma\cap SO_0(p+1,q)$ and $h=[\Gamma:\Gamma_0]\le4$.
Write $p_0:\Gamma_0\backslash X\to\Gamma\backslash X$ for the covering.
For any compact $D$, normality gives
$$
 n_D^\Gamma\circ p_0([z])=\sum_{r\in\Gamma/\Gamma_0}
                 n_D^{\Gamma_0}([r^{-1}z]).
$$
Each summand has the same $L^2$ norm because the deck transformations
preserve the density. The left side has norm $\sqrt h\,\|n_D^\Gamma\|_2$.
The triangle inequality therefore yields
\begin{equation}\label{eq:finitecover}
 \|n_D^\Gamma\|_2\le\sqrt h\,\|n_D^{\Gamma_0}\|_2
                  \le 2\|n_D^{\Gamma_0}\|_2 .
\end{equation}
Taking $D=D_j$ proves \eqref{eq:count}. This argument uses no length
bound on a system of coset representatives.

Since $\cosh\rho_X=|x|$ is comparable to the Euclidean norm of $(x,y)$
on $X$, the compact family of frames and \eqref{eq:mod} give
$|\psi_{N,P}(z)|\le e^{-N(j-c_0)}$ for $j\le\rho_X(z)<j+1$,
with $c_0$ uniform. Fix an integer $J>c_0+2$. For large $N$,
\begin{equation}\label{eq:tail}
 \left\|\sum_{\gamma:\,\rho_X(\gamma z)\ge J}
                   |\psi_{N,P}(\gamma z)|\right\|_{L^2(M)}
 \le C_\Gamma\sum_{j\ge J}e^{-N(j-c_0)+b_3(j+1)}
 \le C_\Gamma' e^{-c N}.
\end{equation}
The remaining sum of absolute values is bounded by $n_{D_J}$.
Thus the series
$$
                 \Phi_{N,P}(z)=\sum_{\gamma\in\Gamma}
                                      \psi_{N,P}(\gamma z)
$$
converges absolutely almost everywhere, with the sum of moduli in
$L^2(M)$. On each compact subset of $X$ the absolute sum is in $L^2$
by local lifting. Dominated convergence permits distributional testing
of the series in each chart, giving a weak eigenfunction with the
displayed eigenvalue. No bound on the differentiated series is used.

\subsection{Separating one orbit locally}
Let $Z_\Gamma=\Gamma\cap\{I,-I\}$. Choose $P_*$ so that its unoriented
plane has stabilizer $Z_\Gamma$ in $\Gamma$. For a nonscalar matrix
the condition of preserving a two-plane is a proper algebraic condition
on the Grassmannian. If it held on a nonempty open set of positive
planes, it would hold on all two-planes, and intersecting such planes
would show that the matrix preserves every line. Use countability of
$\Gamma$ and Baire's theorem.

For $\gamma\notin Z_\Gamma$, $C_{P_*}$ and $\gamma^{-1}C_{P_*}$
intersect in at most two points. Choose $z_*\in C_{P_*}$ outside all
these intersections. Choose a frame at $P_*$ taking $e_1$ to $z_*$
and extend by the local construction of Section~\ref{sec:gram}.
Fix an initial compact family of these frames near $P_*$ and
then $J$ as in \eqref{eq:tail}. Take a relatively compact
neighborhood $U_0$ of $z_*$ injecting into $M$. There are only finitely
many $\gamma$ with $\gamma\overline U_0\cap D_J\ne\varnothing$.
For the nonscalar elements in this list, the factor raised to the
power $N$ in the modulus at $\gamma z_*$ is strictly less than one
when $P=P_*$. After shrinking the neighborhood to $U$ and the family
of planes, these factors are uniformly bounded away from one. The
remaining tail is controlled by \eqref{eq:tail}. The scalar terms are kept separately. Since
$\psi_{N,P}(-z)=(-1)^N\psi_{N,P}(z)$, they add for the allowed parities,
and the preceding bounds give
\begin{equation}\label{eq:mainlocal}
          \|\Phi_{N,P}-|Z_\Gamma|\psi_{N,P}\|_{L^2(U)}
                                     \le C_\Gamma e^{-cN}.
\end{equation}
If $-I\in\Gamma$ and $N$ is odd, the scalar translates instead cancel
in pairs. This is the source of the parity condition in the construction.

\section{A lower bound for multiplicities}\label{sec:gram}
\subsection{Position and phase on a transverse slice}
Apply the inverse of the fixed reference frame at $P_*$ and conjugate
$\Gamma$ accordingly, so that $z_*=e_1$ and $P_*=P_0$.
Use local coordinates on $U$ given by
$$
  Z(t,z)=\left(\sqrt{1-t^2-z^\top J_0 z},t,z\right),\quad
  z\in\R^k,\quad J_0=\diag(I_{p-1},-I_q).
$$
Write a nearby plane as the graph $P=(a,b)\in\R^{2k}$ spanned by
$e_1+a,e_2+b$, where $a,b$ are in the last $k$ coordinates.
Apply Gram--Schmidt for $Q$ on the positive plane to obtain the first
two frame vectors $u_1(P),u_2(P)$, and extend to a smooth full frame.
The center $c_P(t)$ of the circle in the slice of fixed $t$ satisfies
$$
          c_P(t)=\sqrt{1-t^2-c_P(t)^\top J_0 c_P(t)}\,a+t b .
$$
It is smooth near zero by the implicit function theorem. Take a smooth
local branch of
$$
 \phi_P(t,z)=\arg\left(\langle Z(t,z),u_1(P)\rangle_Q+
                         i\langle Z(t,z),u_2(P)\rangle_Q\right),\quad
 \xi_P(t)=\partial_z\phi_P(t,c_P(t)).
$$
At $t=0$ and the origin of the parameter space,
$$
              D_P c_P(0)=(I,0),\quad D_P\xi_P(0)=(0,J_0).
$$
To check this, choose the reference frame to be the identity.
The first two vectors are $e_1+a+O(|P|^2)$ and $e_2+b+O(|P|^2)$,
since the changes made by orthonormalization start in degree two.
At $t=0$ the equation of the center gives $c_P(0)=a+O(|P|^2)$.
For $z$ near zero we have the expansion
$$
 \phi_P(0,z)=\frac{z^\top J_0 b}{\sqrt{1-z^\top J_0z}}+O(|P|^2),
$$
with the same remainder bound after one $z$-derivative, by smoothness.
The phase for $P=0$ vanishes identically on this slice, so evaluating
the derivative at the moving center introduces no further linear term.
Thus the combined differential is $\diag(I,J_0)$. By uniform closeness to this differential on a small
convex parameter box and a fixed interval $|t|<t_0$ we obtain
\begin{equation}\label{eq:separation}
        |c_P(t)-c_{P'}(t)|+|\xi_P(t)-\xi_{P'}(t)|
                                    \ge c_1|P-P'| .
\end{equation}

In this chart write
$$
       \psi_{N,P}(Z(t,z))=A_P(t,z)e^{-N F_P(t,z)+iN\phi_P(t,z)} .
$$
The amplitude $A_P$ is smooth and bounded above and below by positive
constants. Uniformly in the box,
\begin{equation}\label{eq:normal}
 F_P(t,z)\sim |z-c_P(t)|^2,\quad
             |\partial_z F_P(t,z)|\lesssim |z-c_P(t)|.
\end{equation}
At $P=0$ the first function is
$\tfrac12\log(1+|y|^2)-\tfrac12\log(1-|x'|^2/(1+|y|^2))$,
which is $|z|^2/2+O(|z|^4)$ uniformly in $t$. Its transverse Hessian
is positive definite at zero, and this remains true at each nearby center. Taylor expansion about their minima proves
\eqref{eq:normal} after shrinking the chart. All derivatives of any
fixed order are uniformly bounded there.

\subsection{The local Gram matrix}
Choose a nonnegative smooth cutoff $\chi\le1$ supported in $U$, equal
to one on a smaller chart. Restrict the parameter box so that a fixed
neighborhood of the centers for $|t|\le t_0/2$ lies in the smaller
chart, and take the support inside $|t|<t_0$. The constants in
\eqref{eq:separation} and \eqref{eq:normal} can be fixed before this
last restriction. With the smooth density understood, let
$$
                   G_{PP'}=\int_U\chi\,\psi_{N,P}\overline{\psi_{N,P'}}.
$$
Integrating in a ball of radius comparable to $N^{-1/2}$ about each
center gives $G_{PP}\ge c_2N^{-k/2}$. For every integer $L\ge1$,
\begin{equation}\label{eq:off}
       |G_{PP'}|\le C_L N^{-k/2}(1+\sqrt N |P-P'|)^{-L}.
\end{equation}
We verify this at each fixed $t$. Write $D=|P-P'|$. When the centers
are separated by at least $\eta D$ for a fixed small $\eta>0$, use
$$
 |z-c_P|^2+|z-c_{P'}|^2
 =2|z-(c_P+c_{P'})/2|^2+\tfrac12|c_P-c_{P'}|^2 .
$$
The Gaussian integral is then at most
$C N^{-k/2}\exp(-cN\eta^2D^2)$. Otherwise
\eqref{eq:separation} separates the phase gradients at the two centers
by at least $(c_1-\eta)D$. Evaluating them at the same center costs at
most $C\eta D$. Take $\eta$ sufficiently small. Every positive order
$z$-derivative of the phase difference is $O_L(D)$ by smooth dependence
on $P$. By taking the chart small enough, the difference of gradients
is then bounded below by $c_3D$ on the entire slice of the support.

For $\sqrt N D>1$ in this second case write
$\theta=(\phi_P-\phi_{P'})/D$. All positive order derivatives of
$\theta$ are bounded uniformly and $|\nabla_z\theta|\ge c_3$.
Let $a_N$ denote the product of the two decaying factors, the smooth
amplitudes, the cutoff and the volume density. For every multi-index
$\alpha$ we have
$$
 |\partial_z^\alpha e^{-N F_P}|
 \le C_\alpha N^{|\alpha|/2} e^{-cN|z-c_P|^2},\quad
 \|\partial_z^\alpha a_N\|_{L^1_z}\le C_\alpha N^{(|\alpha|-k)/2}.
$$
Indeed, a term with $r$ first derivatives and $s$ higher derivatives
of $F_P$ costs at most $C_\alpha N^{r+s}|z-c_P|^r$ before Gaussian
decay, with $r+2s\le|\alpha|$. Absorb
$(\sqrt N|z-c_P|)^r$ into half the Gaussian and use \eqref{eq:normal}.
Leibniz's rule and integration in $z$ give the second bound.

The operator
$$
 \frac{\nabla_z\theta\cdot\nabla_z}{iND|\nabla_z\theta|^2}
$$
fixes $e^{iND\theta}$. Transferring it to $a_N$ by integration by parts
$L$ times bounds the slice integral by
$C_L(ND)^{-L}N^{(L-k)/2}=C_LN^{-k/2}(\sqrt N D)^{-L}$.
If $\sqrt N D\le1$, direct Gaussian integration suffices, including on
the diagonal. Integrating in $t$ proves \eqref{eq:off}.

Choose a grid of spacing $A/\sqrt N$ in the $2k$-dimensional parameter
box. Fix $L>2k$ and then take $A$ so large that
$$
           C_L\sum_{j\in\Z^{2k}\setminus\{0\}}
                       (1+A|j|)^{-L}<c_2/2 .
$$
Every off-diagonal row sum is at most $c_2N^{-k/2}/2$.
The norm of any linear combination of the local seeds in $L^2(\chi)$
is at least $c N^{-k/4}$ times the Euclidean norm of its coefficients.
The grid $\mathcal G_N$ has size comparable to $N^k$ for fixed $A$,
since the parameter box has dimension $2k$. By \eqref{eq:mainlocal}
and Cauchy--Schwarz in the grid index, for any coefficients $(b_P)$,
$$
 \left\|\sum_{P\in\mathcal G_N} b_P\Phi_{N,P}\right\|_{L^2(M)}
 \ge \left(c|Z_\Gamma|N^{-k/4}-C_\Gamma N^{k/2}e^{-c'N}\right)
       \left(\sum_{P\in\mathcal G_N}|b_P|^2\right)^{1/2}.
$$
Here the global norm dominates the local norm with weight $\chi$
because $U$ injects into $M$. For all sufficiently large admissible
$N$ the coefficient on the right is positive. This proves
Theorem~\ref{th:mult}.

\section{Uniformity near a compact quotient}\label{sec:stable}

We record how much of the multiplicity bound persists under deformation.
We work in the linear model, in the relative topology of the specified
representations. For comparison, see Kannaka \cite[Theorem~1.4]{Ka2}
and the logarithmic stable lower bound recalled in
\cite[Fact~6.9]{KaKo} for compact anti-de Sitter three-manifolds.

\begin{corollary}\label{cor:uniform}
In Theorem~\ref{th:mult}, suppose $\Gamma\backslash X_{p,q}$ is compact.
There is a neighborhood of the inclusion in
$\operatorname{Hom}(\Gamma,O(p+1,q))$, with the topology of pointwise
convergence, such that for all faithful representations in that
neighborhood acting freely and properly discontinuously, the constants
$c_\Gamma,N_\Gamma$ may be taken the same. The original parity condition
suffices.
\end{corollary}

\begin{proof}
Compactness of the quotient and a partition of unity give a nonnegative
$\chi\in\CC(X)$ with $\sum_{\gamma\in\Gamma}\chi(\gamma^{-1}x)=1$,
where $X=X_{p,q}$. For a representation $\varphi$
as in the statement set
$$
       S_\varphi(x)=\sum_{\gamma\in\Gamma}
                  \chi(\gamma^{-1}x)\varphi(\gamma)\gamma^{-1}x .
$$
This is a locally finite sum in the ambient vector space. It satisfies
$S_\varphi(\gamma x)=\varphi(\gamma)S_\varphi(x)$. On any fixed compact
set it tends in $C^\infty$ to the inclusion of $X$ as $\varphi$ tends
to the original representation. Applying this to a compact set meeting
every orbit, equivariance implies that $Q(S_\varphi)>0$ everywhere and
$$
                   F_\varphi=S_\varphi/\sqrt{Q(S_\varphi)}
$$
is a local diffeomorphism $X\to X$ for all sufficiently close $\varphi$.

Pull back an auxiliary Riemannian metric from $\varphi(\Gamma)\backslash X$
to the target $X$. Its pullback by $F_\varphi$ is $\Gamma$-invariant,
hence complete by compactness of the original quotient. A local isometry
from a connected complete Riemannian manifold to a connected Riemannian
manifold is a covering, by lifting geodesics. This covering has one sheet.
Indeed $X$ retracts onto $S^p$. For $p\ge2$ it is simply connected.
For $p=1$ the restriction of $F_\varphi$ to a fixed generating circle
is homotopic to its inclusion by closeness on that compact circle.
The induced map on fundamental groups is therefore onto.

For any fixed compact set $D$ in $X$, the sets $F_\varphi^{-1}(D)$
are contained in one compact set $D^+$ for all sufficiently close
$\varphi$. To see this, cover $D$ by finitely many small coordinate
balls and take larger concentric balls. Uniform $C^1$ closeness to the
identity on the larger balls makes their images cover the smaller
balls. In coordinates with radii $r$ and $2r$, write
$F_\varphi(x)=x+e_\varphi(x)$. For $\|e_\varphi\|_\infty<r/2$ and
$\|De_\varphi\|_\infty<1/2$, the map $x\mapsto y-e_\varphi(x)$
is a contraction of the larger closed ball into itself whenever
$|y|\le r$. Its fixed point maps to $y$.
Global injectivity excludes any further preimages. Thus for any
fixed compact sets $D_1,D_2$,
$$
 \{\gamma:D_1\cap\varphi(\gamma)D_2\ne\varnothing\}
 \subseteq\{\gamma:D_1^+\cap\gamma D_2^+\ne\varnothing\}.
$$
The last set is finite.

Apply Proposition~\ref{prop:mean} in the connected group $SO_0(p+1,q)$
to $\Lambda_0=\varphi(\Gamma)\cap SO_0(p+1,q)$. The dependence on the
discrete subgroup is through the overlap number of a fixed compact set.
The preceding finite-set inclusion bounds that number uniformly, since
$\Lambda_0\subset\varphi(\Gamma)$. Inequality~\eqref{eq:finitecover}
applied to $\Lambda=\varphi(\Gamma)$ then gives \eqref{eq:count}
with the same constants throughout the neighborhood. With the frame
family fixed, the tail estimate \eqref{eq:tail} is therefore uniform as well.

Fix the original plane, point and initial chart in
Section~\ref{sec:seed}. After fixing $J$, the finite-set comparison
above shows that only a common finite list of elements can carry the
chart into $D_J$. Among these, the original nonscalar terms stay
uniformly small on shrinking the chart, the parameter box and the
neighborhood of the inclusion, by continuity at the original point.
The chart remains injective on the quotients by the same comparison.
An element originally equal to $-I$ remains $-I$, since its image $A$ satisfies
$(A-I)(A+I)=0$ and $A-I$ is invertible near $-I$. A new $-I$ cannot occur, by applying
the finite-set comparison to a compact set containing a point and its
negative. Thus \eqref{eq:mainlocal} is uniform. The remaining Gram
estimates take place on a fixed chart of $X$ and are independent of
the group. This proves the corollary.
\end{proof}

The eigenvalues in Theorem~\ref{th:mult} may have infinite multiplicity.
The uniformity in Corollary~\ref{cor:uniform} concerns the lower bound
in a single neighborhood, with the hypotheses on the perturbed action
as stated. For the separate stability of properness and cocompactness
in real rank difference one, see Kassel and Tholozan
\cite[Theorem~1.9 and Remark~1.10]{KT}.

\medskip
\Needspace{10\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}